\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor}
\definecolor{link}{RGB}{19,67,101}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Additive energy and pair correlations of randomly dilated integer sets at a single radius},pdfauthor={Luca Pezzullo},
 pdfsubject={Metric number theory and additive combinatorics},
 pdfkeywords={Pair correlation, additive energy, random dilations, metric number theory, rational approximation.}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\calG}{\mathcal G}
\newcommand{\calP}{\mathcal P}

\newcommand{\calD}{\mathcal D}
\newcommand{\dif}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\DeclareMathOperator{\Var}{Var}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Additive energy and pair correlations of\\[3pt]
randomly dilated integer sets at a single radius\par}
\vspace{11pt}
{\large Luca Pezzullo}\\[3pt]
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[2pt]
31 December 2026
\end{center}
\begingroup\small
\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. AI systems contributed to the mathematical constructions, proofs, searches of the literature, internal checks, and the drafting, translation and revision of the manuscript. They also designed, implemented and ran finite computational checks. The proofs do not depend on these computations.\par
\medskip
\noindent\textbf{Abstract.} For $N$ distinct integers and a uniform multiplier on the circle, we count ordered pairs of distinct integers whose dilates are less than $s/N$ apart. At any one fixed $s>0$, the count divided by $N$ converges in probability to $2s$ if and only if the additive energy is $o(N^3)$. This is equivalent to convergence in $L^p$ for every $1\le p<2$. The variance can diverge even for initial segments of one increasing sequence. We give a diameter-independent rate, a criterion for selected pairs, and the homogeneous subsequence results asked for by Ram\'irez. The proof controls prime divisors of the reduced coefficients associated with incident and disjoint edges at a common rational centre.\par
\medskip
\noindent\textit{MSC 2020.} Primary 11K06. Secondary 11B30, 11K55.\par
\noindent\textit{Keywords.} Pair correlation, additive energy, random dilations, metric number theory, rational approximation.\par
\endgroup

\section{Introduction}

A random dilation brings any given pair of distinct integers within $s/N$ of each other modulo one with probability $2s/N$ for $N>2s$. Many pairs may become close at the same rational multiplier. When do their fluctuations average out?

Write $\N=\{1,2,\ldots\}$ and $\T=\R/\Z$, let $\mu$ be Lebesgue probability measure on $\T$, and write $\|t\|$ for the distance to the nearest integer. For a finite set $X\subset\Z$ of size at most $N$, put
\[
 r_X(d)=\#\{(x,y)\in X^2:x-y=d\},\qquad
 E(X)=\sum_{d\in\Z}r_X(d)^2.
\]
We use the ordered statistic
\begin{equation}\label{eq:ordered}
 R_X(s,\alpha)=\frac1N\sum_{\substack{x,y\in X\\ x\ne y}}
          \ind_{\{\|(x-y)\alpha\|<s/N\}},
 \qquad \alpha\in\T .
\end{equation}
Its mean is $2s|X|(|X|-1)/N^2$ for $N>2s$.

\begin{theorem}\label{th:main}
Let $X_N$ be any set of $N$ distinct integers for each $N$. Fix one real number $s_0>0$. The following conditions are equivalent as $N\to\infty$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item[(i)] $E(X_N)=o(N^3)$.
\item[(ii)] $R_{X_N}(s_0,\cdot)\to 2s_0$ in probability.
\item[(iii)] For every $S>0$, $\sup_{0\le s\le S}|R_{X_N}(s,\cdot)-2s|\to0$ in $L^p(\T)$ for all $1\le p<2$.
\end{enumerate}
The equivalence also holds for $|X_N|\le N$ if both targets are replaced by the corresponding exact means. Neither nesting nor a bound on the diameter is required.
\end{theorem}

The range of $p$ is sharp. For every nondecreasing function $f\ge1$ tending to infinity there is an increasing sequence with initial sets $X_N$ satisfying (i) and
\[
           \Var R_{X_N}(s,\cdot)\gg_s \frac{\log N}{f(N)}
\]
for every fixed $s>0$ and all sufficiently large $N$. The universal upper bound is $O(s\log(2N))$ for $N>2s$. See Proposition~\ref{prop:variance}.

\subsection{Subsequences}
For an infinite $A\subset\N$ let $A_N$ consist of its first $N$ elements. Say that $A$ has \emph{metric Poissonian pair correlation along} $(N_j)$ if for almost every $\alpha$ the limit $R_{A_{N_j}}(s,\alpha)\to 2s$ holds for every $s>0$. The indices must be chosen independently of $\alpha$. Ram\'irez proved two subsequence theorems when both the multiplier and an additional shift are random. He asked whether they remain true when the shift is zero \cite[Theorems 2.4 and 2.6 and the question following them]{Ram}. A fixed shift is a null slice of the two-parameter problem. The following gives the homogeneous statements. The corrigendum to \cite{Ram} concerns only Theorem 2.7 there.

\begin{corollary}\label{cor:ram}
For every increasing sequence of indices $(N_j)$,
\[
 E(A_{N_j})/N_j^3\longrightarrow0
\]
if and only if every subsequence of $(N_j)$ admits a further subsequence along which $A$ has metric Poissonian pair correlation. In particular, such a sequence of indices exists if and only if
$\liminf_{N\to\infty} E(A_N)/N^3=0$.
\end{corollary}

\begin{proof}
Assume the energy condition. From any subsequence choose the $k$th member of a further subsequence so that the expectation of the supremum in Theorem~\ref{th:main}(iii) for $S=k$ is at most $2^{-k}$. The sum of these suprema is integrable. This gives convergence locally uniformly in $s$ on one set of full measure. If the energy condition fails, pass to indices with normalized energy bounded away from zero. Almost sure convergence at $s=1$ along any further subsequence contradicts Theorem~\ref{th:main}. The last assertion follows by taking indices realizing the lower limit.
\end{proof}

\begin{remark}\label{rem:reverse}
The extraction assertion for all infinite sets already implies the qualitative sufficiency in Theorem~\ref{th:main} for arbitrary sets of size $N$. Otherwise there would be sets $X_j$ of sizes $m_j\to\infty$ with $E(X_j)=o(m_j^3)$ and, for some $s,\eta>0$,
\[
                     \mu\{|R_{X_j}(s,\cdot)-2s|>\eta\}>\eta .
\]
Thin the sequence so that $r_j=\sum_{i<j}m_i=o(m_j)$. Translate the blocks into successive disjoint positive intervals and take their union $A$. At $N_j=m_j+r_j$,
$E(A_{N_j})\le E(X_j)+4r_jN_j^2$, by specifying one old entry and two other entries of an additive quadruple. Pairs meeting earlier blocks cost $O_s(r_j/N_j)$ in $L^1$. Within the last block the count decreases when both the prefactor and the radius are rescaled from $m_j$ to $N_j$. Its $L^1$ change equals the difference of the means,
$2s m_j(m_j-1)(m_j^{-2}-N_j^{-2})=O_s(r_j/N_j)$.
This leaves a failure of convergence in probability on every subsequence of $(N_j)$, contradicting the extraction assertion.
\end{remark}

\subsection{Selected pairs and quantitative bounds}
Let $N\ge2$ and $|X|\le N$. An edge $e=\{x,y\}\in\binom X2$ has length $d_e=|x-y|$. For real weights $w_e$ and radii $0\le s_e\le S$ define
\begin{equation}\label{eq:F}
 F(\alpha)=\frac1N\sum_e w_e\ind_{\{\|d_e\alpha\|<s_e/N\}},
 \qquad M=\frac2{N^2}\sum_e w_es_e .
\end{equation}
Thus $\E F=M$ for $N>2S$. Given numbers $b_e\in[0,1]$, put
\[
  r_b(d)=\sum_{d_e=d}b_e,\qquad E_b=\sum_{d>0} r_b(d)^2 .
\]
For $b_e=1$ throughout, $2E_b=E(X)-|X|^2$. For a graph, taking $b_e$ to be its edge indicator measures the energy of the selected differences alone. Define
\begin{equation}\label{eq:decay}
 L(u)=\log(2/u),\quad
 \Delta(u)=\exp\{-c_0\sqrt{L(u)\log(2+L(u))}\},\quad 0<u\le1,
\end{equation}
where $c_0>0$ is a sufficiently small absolute constant. All unmarked logarithms are natural.

\begin{theorem}\label{th:weighted}
Write $\rho_X=\max\{N^{-1},E(X)/N^3\}$ and assume $N>2S$.
\begin{enumerate}
\item[(a)] Uniformly in the set and in the choice of weights and radii,
\begin{equation}\label{eq:l1}
   \sup_{|w_e|\le1,\ 0\le s_e\le S}\|F-M\|_1
                 \ll (\sqrt S+S)\Delta(\rho_X)^{1/2}.
\end{equation}
\item[(b)] For any fixed $S>0$ and $1\le p<2$,
\begin{equation}\label{eq:graph}
  E_b=o(N^3)\quad\Longleftrightarrow\quad
  \sup_{|w_e|\le b_e,\ 0\le s_e\le S}\|F-M\|_p\longrightarrow0 .
\end{equation}
For the implication from right to left it suffices to take $s_e=S$ and
$w_e=b_e\ind_{\{d_e\in D\}}$ for all choices of $D\subset\N$.
\end{enumerate}
\end{theorem}

In (b), $X$ and the array $b$ may vary with $N$. The choice of edges precedes the choice of $\alpha$. Moving the supremum over edges inside the norm would allow one to select exactly the active edges. At common radius $S$ and $|X|=N$, their expected excess would be $(1-2S/N)S(1-1/N)$. By contrast, the supremum over a common radius in Theorem~\ref{th:main} is inside the norm.

For example, let $X=\{0,\ldots,k-1\}\cup\{(k+1)2^j:0\le j<k\}$ and $N=2k$. All $k^2$ differences across the two parts are distinct by reduction modulo $k+1$. Thus \eqref{eq:graph} applies to the complete bipartite graph, although the interval alone has energy $(2k^3+k)/3$.

\subsection{Relation to earlier work}
The metric problem asks for convergence for almost every multiplier along the entire sequence. Rudnick and Sarnak \cite{RS} proved this for the sequences of $d$th powers with $d\ge2$. In terms of the normalized energy $e_N=E(A_N)/N^3$, Aistleitner, Larcher and Lewko \cite[Theorem 1]{ALL} obtained a sufficient condition of the form $e_N\ll N^{-\delta}$. Bloom, Chow, Gafni and Walker \cite{BCGW} used a truncation of the rational arcs to obtain a logarithmic criterion with a density hypothesis. Bloom and Walker \cite[Theorem 6]{BW} proved sufficiency of $e_N\ll(\log N)^{-C}$ for an absolute $C$ without a density hypothesis. See also Bera and Malavika \cite[Theorem 1.1]{BM}. A recent preprint of Lewko \cite[Theorems 1 and 2]{Lew} gives sufficiency of $e_N\ll(\log N)^{-1-\eps}$ for each $\eps>0$, together with a refinement.

Bourgain's appendix to \cite{ALL} gives an obstruction when $e_N$ stays bounded away from zero along a subsequence. Larcher and Stockinger \cite{LS} obtained a pointwise obstruction to Poissonian pair correlation in this regime. The converse in Theorem~\ref{th:main} fixes the radius in advance, independently of any lower bound for the energy. We use the same structural input, followed by a count of intersections among many translates of a single set.

The distinction between convergence in probability and the metric property is already visible for the primes. Their normalized energy is of order $1/\log N$, and Walker \cite[Theorem~3]{Walk} showed that they are not metric Poissonian. Convergence in $L^1$ for the primes can be read off from \cite[Propositions 2.3 and 4.1]{BCGW}. Indeed, their density parameter $\delta=N/p_N$ has the same order as $e_N$, where $p_N$ is the $N$th prime. For $T=\lfloor\sqrt{\log N}\rfloor$, both
\[
      \frac{\sqrt{\log T}}{T}(e_N/\delta)^{1/2}
              \quad\text{and}\quad e_N T\log T
\]
tend to zero. These estimates control the $L^1$ cost of deleting arcs and the variance of the remaining sum. Gao \cite[Theorems 1 and 2]{Gao} proves concentration and identifies the moment threshold and limiting variance for the primes. Here the energy can tend to zero after normalization at an arbitrary rate, with no density hypothesis. We do not obtain the almost sure conclusion along the full sequence.

\subsection{Plan of the proof}
At each rational centre and at each value of the multiplier, form a graph on $X$. An edge records an active pair at that centre. We bound the cost of deleting edges incident to vertices of high degree. In the remaining graph we estimate the contribution of disjoint edges to the second moment. The two estimates involve different arithmetical constraints. For triples, the large prime factors of a coefficient can be determined from the opposite vertex, outside a set of small weight. For two disjoint edges we can exclude those prime factors altogether. Both arguments use a partition made simultaneously for a whole range of primes.

Sections~\ref{sec:geometry}--\ref{sec:arithmetic} give the geometric and arithmetic estimates. Section~\ref{sec:assembly} combines them, and Section~\ref{sec:moments} proves the moment bounds and the sharpness assertion. Section~\ref{sec:extensions} treats vertex weights and an application to intersections of periodic sets.

\section{Necessity at a prescribed radius}\label{sec:necessity}

We use the Balog--Szemer\'edi--Gowers theorem and Freiman's theorem in the forms stated in \cite[Theorems 1.4 and 1.2]{Shao}. The following consequence records the dependence on the desired excess.

\begin{lemma}\label{lem:steps}
Fix $\eps>0$, $C_1\ge1$ and $K>0$. Suppose $|X|\le C_1N$ and $E(X)\ge\eps N^3$. For all sufficiently large $N$ there exist $B\subset X$, a positive integer $J=O_{\eps,C_1,K}(1)$ and a set $\calD$ of $\gg_{\eps,C_1,K}N$ distinct positive integers such that
\[
                 \sum_{j=1}^J r_B(jd)\ge KN\qquad (d\in\calD).
\]
\end{lemma}
\begin{proof}
Since $E(X)\le |X|^3$, the size of $X$ is comparable with $N$. The two structure theorems give $B\subset X$ with $|B|\ge\delta N$ lying in a proper progression
\[
 P=\left\{v_0+\sum_{i=1}^r n_i v_i: n_i\in\Z,\ 0\le n_i<L_i\right\},
       \qquad |P|=\prod_i L_i\le CN .
\]
Here $\delta>0$, $C$ and the rank bound depend only on $\eps,C_1$. Omit trivial coordinates and reflect the others if necessary to make $v_i>0$.

For an integer $J\ge1$ take all nonzero steps
$d=\sum_i k_i v_i$ with $0\le k_i\le\lfloor(L_i-1)/J\rfloor$. Properness makes the steps distinct, and there are at least $|P|/J^r-1$ of them. The $J+1$ translates $B+jd$, $0\le j\le J$, lie in the progression with lengths $2L_i$, of size at most $2^rCN$. By Cauchy--Schwarz applied to their multiplicity function,
\[
 (J+1)|B|+2\sum_{j=1}^J(J+1-j)r_B(jd)
          \ge \frac{(J+1)^2\delta^2 N}{2^r C}.
\]
Thus $N^{-1}\sum_{j=1}^Jr_B(jd)\ge ((J+1)\delta^2/(2^rC)-C_1)/2$.
Choose $J$ sufficiently large and then take $N$ large in terms of these constants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}, (ii) implies (i)]
Write $s=s_0$, $R=R_X(s,\cdot)$ and $M_R=\E R\le2s$ for $N>2s$. Convergence of $R-M_R$ to zero in probability implies convergence in $L^1$, since
\begin{equation}\label{eq:negative}
   \|R-M_R\|_1=2\E(M_R-R)_+,\qquad 0\le(M_R-R)_+\le2s.
\end{equation}
For $|X|=N$, replacing $2s$ by $M_R$ costs $2s/N$.

If the energy condition fails, apply Lemma~\ref{lem:steps} along a subsequence with $K=2s$ and $C_1=1$. Put $A_d=\sum_{j=1}^J r_B(jd)$ and
\[
 H_d=\{\alpha:\|d\alpha\|<s/(NJ)\},\qquad
 G=\frac{2}{NJ}\sum_{d\in\calD} A_d\ind_{H_d}.
\]
On $H_d$ all $J$ multiples contribute, so $R\ge2K=4s$. Moreover $G\le R$ pointwise, because any given positive difference has at most $J$ representations as $jd$ with $1\le j\le J$. Hence
\[
   \E(R-M_R)_+\ge\tfrac12\E G
      =\frac{2s}{N^2J^2}\sum_{d\in\calD} A_d\gg_{\eps,s}1 .
\]
This contradicts \eqref{eq:negative}. No disjointness of the sets $H_d$ is needed.
\end{proof}

\section{Rational centres and degree truncation}\label{sec:geometry}

Unless stated otherwise, $|X|\le N$ and $0<S<N/2$. Integrals and expectations refer to $\alpha\in\T$. We first consider $0\le w_e\le b_e\le1$ in \eqref{eq:F}. An edge of length $d$ contributes on arcs of radius $s_e/(Nd)$ about the $d$ points of $d^{-1}\Z/\Z$. At each $\alpha$ it contributes at most once. Write $V_\beta$ for the sum at a given rational centre $\beta$, including the weights and the factor $1/N$, so that $F=\sum_\beta V_\beta$. Only finitely many centres occur.

\begin{lemma}\label{lem:off}
For two edges of lengths $d,d'$ and radii $s_e,s_f$ in \eqref{eq:F}, the total measure of intersections of their arcs with distinct centres is at most $4s_e s_f/N^2$. At common radius $S$ the intersections with equal centres have total measure
\begin{equation}\label{eq:common}
                    \frac{2S}{Nh},\qquad h=\frac{\max(d,d')}{\gcd(d,d')}.
\end{equation}
In particular $\E\sum_{\beta\ne\gamma} V_\beta V_\gamma\le M^2$.
\end{lemma}
\begin{proof}
For equal radii see the proof of \cite[Lemma 3.1]{BCGW} and \cite[Lemma 4]{Lew}. Put $u=s_e/(Nd)$, $v=s_f/(Nd')$, $g=\gcd(d,d')$, $\ell=dd'/g$. The differences of centres run through $j/\ell$ modulo one with multiplicity $g$, by the kernel and image of the difference map on the product of the two cyclic groups.

Let $K(x)$ be the length of $[-u,u]\cap[x-v,x+v]$ on the line. It is even and nonincreasing on $[0,\infty)$, with integral $4uv$. Its periodization gives the intersection on the circle. The distinct centres contribute at most
\[
  g\sum_{\substack{j\in\Z\\\ell\nmid j}}K(j/\ell)
       \le 2g\ell\int_0^\infty K(x)\dif x
       = 4s_e s_f/N^2 .
\]
Since $u+v<1$, the equal centres contribute $gK(0)=2g\min(u,v)$. This proves \eqref{eq:common}. Sum the first estimate with coefficients $w_e w_f/N^2$ over all ordered pairs of edges, including the diagonal.
\end{proof}

For a reduced $\beta=a/q\in[0,1)$, with $q=1$ for zero, form a graph $\calG_\beta(\alpha)$ on $X$ by the rule
\begin{equation}\label{eq:graphdef}
  e\in\calG_\beta(\alpha)\quad\Longleftrightarrow\quad
      q\mid d_e,\qquad \|\alpha-\beta\|<S/(N d_e).
\end{equation}
Here and below we identify a graph with its edge set. This graph uses the common upper radius $S$ and every possible pair, even when some weights vanish. In a related counting problem Wang \cite[\S3.3]{Wang} groups contributions by reduced centre and caps the total weight at each centre. We instead keep the information about incidence at the vertices.

For an integer $D\ge2$, delete every edge with an endpoint of degree at least $D$ in $\calG_\beta$. Denote the retained graph by $\calG_{\beta,D}$. The degrees used in this single deletion are all computed before it. Let $U_\beta$ consist of the terms of $V_\beta$ from retained edges, with their original radii and weights. Set
\[
 U=\sum_\beta U_\beta,\qquad
 B_D=\frac1N\E\sum_\beta|\calG_\beta\setminus\calG_{\beta,D}|,\qquad
 Q_D(b)=\frac1{N^2}\E\sum_\beta
                  \left(\sum_{e\in\calG_{\beta,D}}b_e\right)^2 .
\]
Since $0\le U_\beta\le V_\beta$, Lemma~\ref{lem:off} gives
\begin{align}
 0\le M-\E U&\le B_D,\qquad \E U^2\le M^2+Q_D(b),\label{eq:trunc}\\
 \|F-M\|_1 &\le B_D+\big(Q_D(b)+2MB_D\big)^{1/2}. \label{eq:comparison}
\end{align}
Indeed $\E(U-M)^2\le Q_D(b)+2M(M-\E U)$. The use of the original mean $M$ in the distinct-centre estimate accounts for the second term under the square root.

The main arithmetic task is to bound $B_D$ and $Q_D(b)$. Two different choices of $D$ will be useful. For $D=2$ the retained graph is a matching and even its discarded part can be estimated in terms of $E(X)$. For large $D$ we will bound the discarded part independently of $E(X)$.

\section{Two estimates for weighted configurations}\label{sec:arithmetic}

We isolate the counting argument from its application to rational arcs. In this section the weights are abstract nonnegative numbers. They need not arise from a graph of the form \eqref{eq:graphdef}.

\subsection{The hypotheses and the height estimates}

For each unordered triple $T=\{x,y,z\}$ of distinct points of $X$, put
\[
 g_T=\gcd(y-z,z-x),\qquad (a_x,a_y,a_z)=\frac1{g_T}(y-z,z-x,x-y).
\]
We take positive greatest common divisors. Each absolute coefficient is attached to the vertex opposite the corresponding difference. The coefficients are pairwise coprime, have sum zero and satisfy $a_x x+a_y y+a_z z=0$. Define $h(T)=\max_i|a_i|$. We require
\begin{equation*}\tag{T}\label{cond:T}
 \sum_{\substack{z\in X\setminus\{x,y\}\\ l\mid a_z}} w(\{x,y,z\})
       \le\frac{C}{N^2 l}\qquad(x\ne y,\ l\in\N).
\end{equation*}

Our second configuration is an ordered pair $(e,f)$ of disjoint edges with symmetric weight $w(e,f)=w(f,e)$. Set
\[
 g=\gcd(d_e,d_f),\quad a_e=d_e/g,\quad a_f=d_f/g,\quad
 h(e,f)=\max(a_e,a_f).
\]
The condition is
\begin{equation*}\tag{P}\label{cond:P}
 \sum_{\substack{f\cap e=\varnothing,\ x\in f\\ l\mid a_e}}w(e,f)
       \le \frac{C}{N^3l}
                  \qquad(e\in\tbinom X2,\ x\in X,\ l\in\N).
\end{equation*}
The summation variable is the edge $f$. Summing over $x$ counts each $f$ twice, whence
\begin{equation}\label{eq:marginal}
       \sum_{\substack{f\cap e=\varnothing\\ l\mid a_e}} w(e,f)
                   \le\frac{C}{2N^2 l}.
\end{equation}

\begin{proposition}\label{prop:height}
There is an absolute $c>0$ such that, in either model and for all $H\ge2$,
\begin{equation}\label{eq:height}
 \sum_{h\ge H}w\ll C\Lambda(H),\qquad
 \Lambda(H)=\exp\{-c\sqrt{\log H\,\log(2+\log H)}\}.
\end{equation}
The complementary sums satisfy
\begin{equation}\label{eq:low}
 \sum_{h<H}w\ll CH
 \begin{cases}
  (E(X)/N^3)^{1/2}&\text{under \eqref{cond:T}},\\
  E(X)/N^3&\text{under \eqref{cond:P}} .
 \end{cases}
\end{equation}
In particular, the total weight in either case is $O(C\Delta(\rho_X))$.
\end{proposition}

\begin{proof}[Preliminary bounds and proof of \eqref{eq:low}]
Normalize $C=1$, the case $C=0$ being immediate. Either total weight is at most one. Taking $l=h$ in the condition corresponding to a largest coefficient gives
\begin{equation}\label{eq:individual}
        w(T)\le\frac1{N^2h(T)},\qquad
        w(e,f)\le\frac1{N^3 h(e,f)} .
\end{equation}
For the latter bound exchange the edges if needed and prescribe one endpoint of the other edge.

For triples fix the order $x<y<z$. At exact height $h$ there are $O(h)$ coefficient vectors, since one coefficient is $\pm h$ and the sum is zero. For fixed nonzero $a,b,c'$ let $r(v)$ count representations $v=ax+by$. Then
\[
 \sum_v r(v)^2=\sum_d r_{aX}(d) r_{bX}(d)\le E(X),
 \qquad \sum_{z\in X}r(-c'z)\le \sqrt{NE(X)}.
\]
We used Cauchy--Schwarz and invariance of energy under nonzero integer dilation. For edge pairs there are again $O(h)$ vectors, and for fixed $(a_e,a_f)=(a,b)$ the count is at most
$\sum_{n\ge1}r_X(an)r_X(bn)\le E(X)$. Combining with \eqref{eq:individual} proves \eqref{eq:low}. Once \eqref{eq:height} is known, take $H=\max(2,\rho_X^{-1/4})$ and choose $c_0$ small enough in \eqref{eq:decay}.
\end{proof}

For the proof of \eqref{eq:height} we continue with $C=1$. For any one absolute coefficient $a$, with positions fixed by the ordering, we have
\begin{equation}\label{eq:div}
        \sum_{l\mid a} w\le 1/l \qquad(l\in\N).
\end{equation}
The sum on the left is over configurations satisfying the indicated divisibility condition, with $l$ fixed. This follows by summing \eqref{cond:T} over the two other points or \eqref{eq:marginal} over the first edge, using symmetry for the other edge. If $A$ is the product of all absolute coefficients, pairwise coprimality yields
\begin{equation}\label{eq:power}
                  \sum_{p^j\mid A} w\le 3/p^j
                       \qquad(p\text{ prime},\ j\ge1).
\end{equation}
Only \eqref{eq:div} will be used with general composite divisors.

\subsection{Prime divisors in a dyadic interval}

Let $P$ be a sufficiently large power of two with $P\le N^2$. Throughout this subsection restrict the original weight to the range
\begin{equation}\label{eq:range}
              P\le h\le\min(N^2,2^{P^{1/4}}).
\end{equation}
All degrees and marginals in the argument below refer to this restriction. For $n\ge1$ put $[n]_P=\prod_{P\le p<2P}p^{v_p(n)}$, where $p$ runs over primes and $v_p$ denotes the $p$-adic valuation.

\begin{lemma}\label{lem:prime}
Outside a set of configurations of weight $O(P^{-1/64})$ in \eqref{eq:range}, the following conclusions hold.
\begin{enumerate}
\item[(i)] Under \eqref{cond:P}, $[a_e a_f]_P=1$.
\item[(ii)] Under \eqref{cond:T}, there is a function $D_P:X\to\N$ such that
$[|a_v|]_P=D_P(v)$ at all three vertices $v$ of every remaining triple.
\end{enumerate}
\end{lemma}

The function in (ii) is chosen once for the whole interval of heights in \eqref{eq:range}. It may depend on the weights. We prove the lemma in several steps. Put
\[
       \tau=P^{-1/64},\qquad \sigma=P^{-1/16},\qquad
       \kappa=P^{-1/8}.
\]
In particular $\sigma N>1$. For a prime $p\in[P,2P)$, the classes at level $j\ge0$ are the nonempty intersections of $X$ with the residue classes modulo $p^j$. The children of a class are its subclasses at level $j+1$. Call a class large if it contains at least $\sigma N$ points of $X$.

\paragraph{The exceptional mass for a prime.}
An edge $e$ separates at level $\nu_e=v_p(d_e)$, meaning that its endpoints are together at level $\nu_e$ and in distinct children at the next level. A triple separates at the minimum valuation of its three differences. If the three vertices then occupy three children, $p\nmid A$. If they occupy two children, $p$ divides exactly the coefficient of the vertex that is alone.

For triples let $L_p$ be the weight with three occupied children at separation and at least one of them large. For pairs of edges let $L_p$ be the weight with $\nu_e=\nu_f$ and at least one endpoint in a large child at the separation of its own edge. We claim that
\begin{equation}\label{eq:collision}
                      \sum_{P\le p<2P} L_p\ll P^{21/32}.
\end{equation}
For triples, fix $x,y$ and vary $z$. For edge pairs, fix $f$ and $x$ and vary $y$ in $e=\{x,y\}$. In the two cases use the respective signed ratios and weights
\[
     \frac{z-x}{y-x},\quad W_z=N^2 w(\{x,y,z\}),
   \qquad
     \frac{y-x}{d_f},\quad W_y=N^3 w(e,f).
\]
In either case $\sum_i W_i\le1$ and $\max_i W_i\le1/P$, by the hypotheses with $l=1$ and by \eqref{eq:individual}. For edge pairs we fix $f$ as the first edge in \eqref{cond:P}. The index set and these weights use the full restriction \eqref{eq:range}, independently of $p$.

For each prime count only the configurations in $L_p$ for which the varying vertex lies in a large child at separation. In these configurations the unreduced numerator and denominator have the same valuation $j$, determined by the fixed denominator. Divide both by $p^j$. The denominator becomes invertible modulo $p$, and the class of the free vertex modulo $p^{j+1}$ fixes the residue of the ratio. At most $1/\sigma$ residues can arise, since the large children at that level are disjoint.

Write $B_{p,r}$ for the sum of $W_i$ over the eligible indices of residue $r$. The signed ratios are distinct for distinct indices and their reduced numerators and denominators have absolute value at most $2^{P^{1/4}}$. Coincidence modulo $p$ forces $p$ to divide a nonzero cross difference of absolute value at most $2^{1+2P^{1/4}}$. Hence any two different indices coincide for at most $O(P^{1/4})$ primes. Separating the diagonal gives
\[
 \sum_{p,r} B_{p,r}^2
    \le 2P\sum_i W_i^2+O(P^{1/4})\Big(\sum_i W_i\Big)^2
    \ll P^{1/4}.
\]
Cauchy--Schwarz over at most $2P/\sigma$ positions gives
$\sum_{p,r}B_{p,r}\ll P^{21/32}$. Sum over the at most $N^2$ or $N^3$ fixed choices and undo the normalization. Allow all roles of the free vertex, using symmetry to interchange the edges. This proves \eqref{eq:collision}.

\paragraph{A common partition.}
Call $p$ regular if $L_p\le\kappa/2$. By \eqref{eq:collision} there are $O(P^{25/32})$ irregular primes. By \eqref{eq:power} the configurations with an irregular prime dividing $A$ have weight $O(P^{-7/32})$. We mark them for removal, keeping all weights unchanged during the partition.

For triples use the weighted hypergraph of the triples. For edge pairs use the graph with fixed marginal weights $W(e)=\sum_f w(e,f)$. These weights always include all $f$ from \eqref{eq:range}, even if $f$ subsequently crosses a cut. In either graph, the weight crossing any large class for a regular prime is at most
\begin{equation}\label{eq:cross}
                      3/p+L_p\le\kappa .
\end{equation}
Indeed, if a triple or edge meets both the class and its complement, one of the children it occupies at separation contains the whole class. For triples either $p\mid A$ or the triple contributes to $L_p$. For an edge $e$, each configuration $(e,f)$ with $\nu_f\ne\nu_e$ has $p\mid A$, and the rest contribute to $L_p$.

Start with $X$ as a single block. Delete a vertex if its internal weighted degree is less than $\tau/N$, or split a block into two parts each of size at least $\sigma N$ if the internal weight crossing this cut is at most $\kappa$. Repeat until neither operation is possible. Only edges or triples lying entirely in the current block enter the internal weights. Empty blocks are discarded. Each split decreases
\[
      \sum_{\Omega}\max\{0,\lfloor|\Omega|/(\sigma N)\rfloor-1\}
\]
by at least one, and vertex deletions do not increase it. Thus the loss in graph or hypergraph weight is at most $\tau+\kappa/\sigma$. For edge pairs, discarding configurations in which either edge is lost costs at most twice this, by symmetry.

The internal degree of any vertex in a block $\Omega$ is at most $|\Omega|/N^2$ by \eqref{cond:T} or \eqref{eq:marginal} with $l=1$. Each final block therefore has size at least $\tau N$, and there are at most $1/\tau$ blocks. For each regular $p$ and each final block $\Omega$, choose a deepest class $B_\Omega(p)$ containing at least $\sigma N$ points of that block. The root qualifies and eventually all classes are singletons. Write $b_\Omega(p)$ for its level. Every child contains fewer than $\sigma N$ points of $\Omega$, and
\begin{equation}\label{eq:outside}
                        |\Omega\setminus B_\Omega(p)|<\sigma N,
\end{equation}
since otherwise \eqref{eq:cross} would allow a further split. We now use this one partition for all regular primes in the interval.

\paragraph{Two disjoint edges.}
Fix a regular prime and suppress it in the notation. Call an internal edge exceptional for this prime if some endpoint is outside $B_\Omega$, or both endpoints are in the same child of $B_\Omega$. There are at most $2\sigma N|\Omega|$ such edges per block, hence at most $2\sigma N^2$ overall. Every other internal edge in $\Omega$ has valuation $b_\Omega$.

For each ordered block pair $(\Omega,\Psi)$ for which $b_\Omega(p)\ne b_\Psi(p)$ for some regular $p$, choose just one such prime. Discard all $(e,f)$ with $e\subset\Omega$ and $f\subset\Psi$. Either one of the two edges is exceptional for the chosen prime, or $p\mid a_e a_f$. Thus \eqref{eq:marginal} and \eqref{eq:power} bound the total loss over these block pairs by
\[
                    O\big((\sigma+1/P)/\tau^2\big).
\]
The remaining block pairs have equal depths for each regular prime, although the actual classes may differ.

For one such $p$, suppose $p\mid a_e$. Then $\nu_e>\nu_f$. If $e$ is exceptional, \eqref{eq:marginal} with $l=p$ gives total cost $O(\sigma/p)$. Otherwise $\nu_e$ equals the common depth, so at least one endpoint of $f$ is outside the chosen class of its own block. By \eqref{eq:outside} there are at most $\sigma N/\tau$ such vertices over all blocks. For each $e$ and each prescribed vertex, \eqref{cond:P} costs at most $1/(N^3p)$. Summing gives $O(\sigma/(\tau p))$. This is where prescribing an endpoint is essential.

Interchange the two edges for $p\mid a_f$. Since $\sum_{P\le p<2P}1/p\le2$, all the losses, including the partition and the irregular primes, are bounded by a constant times
\[
 P^{-7/32}+\tau+\kappa/\sigma+(\sigma+1/P)/\tau^2+\sigma/\tau
                  \ll P^{-1/64}.
\]
This proves part (i) of Lemma~\ref{lem:prime}.

\paragraph{Triples.}
Fix a regular prime $p$ and a final block $\Omega$. Call a vertex outside if it lies in $\Omega\setminus B_\Omega(p)$ and put $\zeta=|\Omega\setminus B_\Omega(p)|/N<\sigma$. If exactly one vertex of an internal triple is outside, the differences to that vertex have the same valuation, strictly below the valuation of the remaining difference. Thus $p$ divides the coefficient of the outside vertex. Triples with at least two outside vertices have total weight at most $\zeta^2$ by \eqref{cond:T} with $l=1$ applied to pairs of outside vertices. Sum the internal degrees of the outside vertices at the end of the partition, before any arithmetic deletions. The first kind of triple is counted once, and the second kind at most three times. Consequently
\begin{equation}\label{eq:zeta}
       \tau\zeta\le 3/p+3\zeta^2,\qquad
       \zeta\ll 1/(\tau P),
\end{equation}
where we used \eqref{eq:power} and $\sigma=o(\tau)$.

For this prime mark the following triples for removal.
\begin{itemize}
\item Those with at least two outside vertices. By \eqref{eq:zeta} these have weight $O(1/(\tau^3 P^2))$ over all blocks.
\item Those with two vertices in the same child of $B_\Omega(p)$ and with $p$ dividing the coefficient at the third vertex. There are at most $\sigma N^2$ choices for the pair over all children and blocks. Use \eqref{cond:T} with $l=p$ to get weight $O(\sigma/p)$.
\item Those with $p^2\mid A$, of weight $O(1/p^2)$ by \eqref{eq:power}.
\end{itemize}
Summing over regular primes costs $O(1/(\tau^3P)+\sigma+1/P)$. Together with the previous losses this is $O(P^{-1/64})$.

If all three vertices lie in $B_\Omega(p)$ and $p$ divides some coefficient, the opposite pair has valuation strictly greater than the minimum of the three valuations, hence greater than $b_\Omega(p)$. This is covered by the second removal, even when all three vertices occupy the same child. For a surviving triple the only possible factor $p$ therefore belongs to the unique outside vertex, if present, with exponent one. For each vertex $v$ still in a block let
\[
 D_P(v)=\prod_{\substack{P\le p<2P,\ p\ {\rm regular}\\
                             v\notin B_\Omega(p)}} p
                     \qquad(v\in\Omega),
\]
and use $D_P(v)=1$ for deleted vertices. After also removing the marked irregular-prime configurations, this proves part (ii) and completes Lemma~\ref{lem:prime}.\hfill$\square$

\subsection{Reconstructing the coefficients}

\begin{proof}[Proof of the height tail in Proposition~\ref{prop:height}]
By \eqref{eq:individual} and the trivial counts $N^3,N^4$, the weight with $h>N^2$ and $h\ge H$ is $O(N/\max(N^2,H))=O(H^{-1/2})$. It remains to treat $h\le N^2$. Put $J=\lfloor\log_2 H\rfloor$. We may take $J$ sufficiently large. Constants $c>0$ in exponential bounds may decrease during the proof.

For $2^j\le h<2^{j+1}$, $j\ge J$, set
\[
          Y_j=2^{\lceil\sqrt{j\log j}\rceil}.
\]
Use Lemma~\ref{lem:prime} for every dyadic $P$ with $Y_j\le P\le2^j$. Indeed $Y_j^{1/4}\ge j+1$ for large $j$, so \eqref{eq:range} contains the heights in question. These intervals of primes cover every prime from $Y_j$ to $h$. Each $P$ has one exceptional set for its full height range. Its cost is paid only once, even if several $j$ use it. The sum of the costs is
\begin{equation}\label{eq:primeerror}
 \ll\sum_{\substack{P\ge Y_J\\ P\ {\rm dyadic}}}P^{-1/64}
              \ll\exp(-c\sqrt{J\log J}).
\end{equation}

Fix one absolute coefficient $a$ and let $a_0$ be its part supported on primes below $Y_j$. We use a divisor moment, related to the smooth-number estimate in \cite[Lemma 5]{Lew}. With $\theta=\log j/(4\log Y_j)\le1/2$, \eqref{eq:div} on the original weights gives
\begin{align*}
 \sum w a_0^\theta
 &\le \sum_{\substack{d\ge1\\p\mid d\,\Rightarrow\,p<Y_j}}
                     d^\theta\sum_{d\mid a} w\\
 &\le \prod_{p<Y_j}(1-p^{\theta-1})^{-1}
       \le \exp\{O(j^{1/4}\log j)\}.
\end{align*}
For the last inequality, $p^\theta\le j^{1/4}$, and for $Y\ge2$ the Euler product gives
$\sum_{p<Y}1/p\le \mathrm e\log\zeta(1+1/\log Y)\le \mathrm e\log(1+\log Y)$.
Hence the weight with $a_0>2^{j/4}$ is at most
\[
        \exp\{-\theta j(\log 2)/4+O(j^{1/4}\log j)\}
             \ll\exp(-c\sqrt{j\log j}).
\]
Summing over the coefficients and $j\ge J$ preserves the bound in \eqref{eq:primeerror} with a smaller $c$. For instance, extract half the exponent at $J$ and sum the remaining convergent series.

For disjoint edges both coefficients would now be at most $2^{j/4}$ by Lemma~\ref{lem:prime}(i), which is impossible. For triples put $D(v,j)=\prod_{Y_j\le P\le2^j}D_P(v)$ over dyadic $P$. The partitions can vary with $P$. After they have been chosen, $D(v,j)$ depends only on $v,j$. For a surviving triple,
\[
   |a_x|=D(x,j)u,\qquad |a_y|=D(y,j)v,\qquad 1\le u,v\le 2^{j/4}.
\]
For fixed $x,y,j$ there are at most $4\cdot 2^{j/2}$ signed possibilities for $a_x,a_y$. They determine $a_z=-a_x-a_y\ne0$ and then $z$ by the affine relation. By \eqref{eq:individual} the total remaining weight in this range is at most $4\cdot 2^{-j/2}$. Summing and restoring $C$ proves \eqref{eq:height}.
\end{proof}

\section{Concentration for selected pairs}\label{sec:assembly}

We return to the graphs in \eqref{eq:graphdef}. We may reduce the absolute constants in the exponents of $\Lambda$ and $\Delta$ below. In each application of Proposition~\ref{prop:height}, its original exponent remains available.

\begin{lemma}\label{lem:stars}
Uniformly for integers $D\ge2$,
\begin{equation}\label{eq:B}
               B_D\ll S\min\{\Delta(\rho_X),\Lambda(D)\}.
\end{equation}
\end{lemma}
\begin{proof}
Fix $\beta=a/q$ and $\alpha$. Write $\theta=\|\alpha-\beta\|$ and $r=S/N$. Within each residue class of $X$ modulo $q$, use the real coordinates $x\theta$. Edges in \eqref{eq:graphdef} have length less than $r$ in this coordinate. The entire star of a vertex of degree at least $D$ has diameter less than $2r$. Partition the line twice into half-open intervals of length $6r$, with origins $0$ and $3r$. Boundaries in different partitions are separated by at least $3r$. Hence the star is contained in a single cell of at least one partition.

In each cell containing $k\ge D+1$ points of the residue class give every triple of them weight $1/(Nk)$. Since
\[
           \frac1{Nk}\binom{k}{3}\ge\frac1{9N}\binom{k}{2}
                         \qquad(k\ge3),
\]
the total weight from both partitions dominates $|\calG_\beta\setminus\calG_{\beta,D}|/(9N)$. A cell may contain pairs that are not edges. Sum these weights over centres and integrate in $\alpha$ to define $w(T)$.

For fixed $x,y$ of difference $d=|x-y|$, the weight per partition at any one centre and time, summed over third vertices, is at most $1/N$. Occupying the same cell requires $\theta<6S/(Nd)$. For a contributing triple $q\mid g_T$. If $l\mid a_z$, then $l\mid d/g_T$, so $l\mid d$ and $q\mid d/l$. All such centres belong to the subgroup of order $d/l$. If $l\nmid d$ the sum is empty. Allowing both grids, we obtain \eqref{cond:T} with $C=24S$. This proves the first bound of \eqref{eq:B}.

For an individual triple take the pair at distance $g_T h(T)$. There are at most $g_T$ centres and the weight per partition is at most $1/(ND)$. Thus
\[
                       w(T)\le\frac{24S}{N^2 D h(T)} .
\]
Below height $\sqrt D$ there are $O(h)$ coefficient vectors at each height $h$, and at most $N^2$ triples per vector. This costs $O(S/\sqrt D)$. Above this cutoff use \eqref{eq:height}. Decreasing the exponent constant and handling bounded $D$ by $B_D\le S$ proves the other bound.
\end{proof}

\begin{lemma}\label{lem:residual}
Let $\rho_b=\max(N^{-1},E_b/N^3)$. For all integers $D\ge2$ and real $H\ge2$,
\begin{equation}\label{eq:Q}
 Q_D(b)\ll S\big\{\min(D/N,1)+H E_b/N^3+D\Lambda(H)\big\}.
\end{equation}
In particular $Q_D(b)\ll SD\Delta(\rho_b)$.
\end{lemma}
\begin{proof}
In the square defining $Q_D$, each retained edge meets at most $2\min(D,N)$ retained edges, including itself. As $\E\sum_\beta |\calG_\beta|/N\le S$, the contribution from these terms is $O(S\min(D/N,1))$.

For ordered disjoint edges take the symmetric weights
\begin{equation}\label{eq:edgeweight}
   w(e,f)=\frac{b_e b_f}{N^2}
       \int_\T\sum_\beta
           \ind_{\{e,f\in\calG_{\beta,D}(\alpha)\}}\dif\alpha .
\end{equation}
The denominator $q$ of a common centre divides $g=\gcd(d_e,d_f)$. When $l\mid a_e=d_e/g$, all candidate centres lie in the subgroup of order $d_e/l$, and each contributes for a length at most $2S/(Nd_e)$. At a given centre and time, there are at most $D-1$ retained edges $f$ through a prescribed vertex. Consequently
\begin{equation}\label{eq:pinned}
 \sum_{\substack{f\cap e=\varnothing,\ x\in f\\ l\mid a_e}}w(e,f)
 \le \frac{1}{N^2}\frac{d_e}{l}\frac{2S}{Nd_e}(D-1)
 =\frac{2S(D-1)}{N^3l}
\end{equation}
when $l\mid d_e$, and the left side vanishes otherwise. Summing over vertices gives the marginal bound with the same degree dependence. In particular, $D=2$ gives a matching and $D-1=1$.

The height tail \eqref{eq:height} now costs $O(SD\Lambda(H))$. At low heights we can ignore the degree restriction and use \eqref{eq:common} directly. It yields
\begin{equation}\label{eq:point}
             w(e,f)\le \frac{2S b_e b_f}{N^3h(e,f)} .
\end{equation}
For a fixed reduced vector $(a_e,a_f)=(a,b')$, the sum of $b_e b_f$ is at most
$\sum_{n\ge1}r_b(an)r_b(b'n)\le E_b$. There are $O(h)$ such vectors of height $h$. This gives the middle term in \eqref{eq:Q}. Taking $H=\max(2,\rho_b^{-1/4})$ proves the last assertion for a sufficiently small $c_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:weighted} in $L^1$]
First assume $0\le w_e\le b_e$. For part (a), take $D=2$ and $b_e=1$ for every edge. Since $\rho_b\le\rho_X$ and $0\le M\le S$, Lemmas~\ref{lem:stars} and~\ref{lem:residual} in \eqref{eq:comparison} give \eqref{eq:l1}. For part (b), assume $\rho_b\to0$. With $D$ fixed, $Q_D(b)\to0$ and $B_D\ll S\Lambda(D)$. Apply \eqref{eq:comparison}, then let $D$ tend to infinity. Both arguments are uniform in the arrays. Splitting the weights into positive and negative parts proves the assertions for signed weights.

Conversely, suppose $E_b\ge\eps N^3$ along a subsequence. Since $\sum_d r_b(d)\le N^2/2$ and $r_b(d)\le N$, the differences with $r_b(d)\ge\eps N$ have total weight at least $\eps N^2/2$. There are at least $\eps N/2$ of them. Fix $S>0$, set $\delta=\eps/(8(1+S))$, and choose any $\lfloor\delta N\rfloor$ of these differences as a set $D_0$. With $w_e=b_e\ind_{\{d_e\in D_0\}}$ and $s_e=S$, the mean satisfies
\[
           2S\eps\lfloor\delta N\rfloor/N\le M\le 2S\delta\le\eps/4 .
\]
Whenever $F>0$ it is at least $\eps$. Thus $\E(F-M)_+\ge M/2$, bounded away from zero. This also excludes convergence in probability for this sequence of choices by \eqref{eq:negative} applied to $F$.
\end{proof}

\begin{remark}
For the unselected array $w=b$ alone, convergence at every radius in a sequence decreasing to zero implies $E_b=o(N^3)$. Indeed, take $S<\eps/2$ and keep the terms from all the heavy differences in the preceding proof. Their sum has mean at least $S\eps$ and wherever positive is at least twice the mean of the full statistic. The single-radius converse in \eqref{eq:graph} uses the freedom to select a subset of differences. Theorem~\ref{th:main} dispenses with this freedom for the complete statistic.
\end{remark}

\section{Moments and the quadratic endpoint}\label{sec:moments}

To pass from $L^1$ to higher moments we use a second estimate for $Q_D$. Its dependence on $D$ is much weaker than in \eqref{eq:Q}, at the cost of losing the energy saving.

\begin{lemma}\label{lem:slopes}
For every finite nonempty set $\mathcal R$ of positive slopes,
\begin{equation}\label{eq:slopes}
  \sum_{\substack{d,d'>0\\ d'/d\in\mathcal R}}r_X(d)r_X(d')
                  \ll N^3\sqrt{|\mathcal R|}.
\end{equation}
Consequently, for $H\ge2$,
\begin{equation}\label{eq:kernel}
       \sum_{e,f:\ h(e,f)\le H}\frac{1}{h(e,f)}
                  \ll N^3\log(2H),
\end{equation}
where $h(e,f)=\max(d_e,d_f)/\gcd(d_e,d_f)$ also for edges sharing a vertex.
\end{lemma}

\begin{proof}
Estimate \eqref{eq:slopes} is the incidence bound used just before (4.1) in \cite{Lew}. Here is an elementary grid proof. The sum counts pairs of points in $X^2$ increasing in both coordinates. On a positive-slope line with $n\ge k\ge2$ grid points, order them by first coordinate. Both coordinate ranks in $X$ increase, so the sum of all the rank increments in the two coordinates is at most $2N$. At least $(n-1)/2\ge k/4$ consecutive pairs have combined rank increment at most $4N/(k-1)\le8N/k$. There are $O(N^2(N/k)^2)$ possible such pairs in the grid, and each determines one line. Thus at most $O(N^4/k^3)$ positive-slope lines contain at least $k$ points.

Write $L=|\mathcal R|$. For $L\ge N^2/4$ the trivial bound $N^4$ suffices. Otherwise put $k_0=\lceil N/\sqrt L\rceil$. Lines with fewer than $k_0$ points contribute at most $Lk_0 N^2$, by partitioning the grid for each slope. Lines with $k\le n<2k$ contribute $O(N^4/k)$, whose sum over $k=2^i k_0$, $i\ge0$, is $O(N^4/k_0)$. This proves \eqref{eq:slopes}. There are at most $T^2$ positive rational slopes of height at most $T$. Grouping the heights in dyadic intervals gives \eqref{eq:kernel}.
\end{proof}

\begin{proposition}\label{prop:tail}
For the unweighted, unordered full count $F_S=R_X(S,\cdot)/2$ and $N>2S>0$,
\begin{align}
  \mu\{F_S>T\}&\ll \frac{S^2+S\log^4(2T)}{T^2}
                                          &&(T\ge2),\label{eq:tail}\\
  \E F_S^q&\ll_q S+S^q                     &&(1<q<2).\label{eq:q}
\end{align}
\end{proposition}
\begin{proof}
Use \eqref{eq:point} and \eqref{eq:kernel} for the low heights in Lemma~\ref{lem:residual}, and keep the high-height estimate unchanged. Including the incident edges gives
\[
           Q_D(\mathbf 1)\ll S\{1+\log(2H)+D\Lambda(H)\}.
\]
For $H=\exp(A\log^2(2D))$ with a sufficiently large absolute $A$, this yields
\begin{equation}\label{eq:logD}
                        Q_D(\mathbf 1)\ll S\log^2(2D).
\end{equation}
Indeed, $\Lambda(H)\ll\exp(-c'\sqrt{\log H})$ with $c'>0$ absolute. We can choose $H$ even larger than $N^2$ because \eqref{eq:height} holds throughout that range.

Now take $D=\lceil\exp(B\log^2(2T))\rceil$ with $B$ large enough that $\Lambda(D)\ll T^{-1}$. In \eqref{eq:trunc}, $F_S-U$ is nonnegative with mean at most $B_D\ll S/T$, and $\E U^2\ll S^2+S\log^4(2T)$. Markov's inequality at $T/2$ for the loss and the second moment bound at $T/2$ for $U$ prove \eqref{eq:tail}.

For $T_0=\max(2,S)$, the contribution of $F_S\le T_0$ to \eqref{eq:q} is at most $S T_0^{q-1}$. Above $T_0$ sum \eqref{eq:tail} on the intervals $(2^j T_0,2^{j+1} T_0]$. The $S^2$ term costs $O_q(S^2 T_0^{q-2})$ and the other term costs $O_q(S)$ since $\sup_{x\ge 2}x^{q-2}\log^4(2x)<\infty$ and $\sum_{j\ge0}2^{(q-2)j}(1+j)^4$ converges. This proves \eqref{eq:q}.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{th:main} and~\ref{th:weighted}]
For $1<p<q<2$ let $\lambda=(1/p-1/q)/(1-1/q)$. All statistics in \eqref{eq:F} with $|w_e|\le1$ satisfy $|F|\le F_S$ and $|M|\le S$. Hence
\[
    \|F-M\|_p\le \|F-M\|_1^\lambda\|F-M\|_q^{1-\lambda}
                  \ll_{S,p,q}\|F-M\|_1^\lambda
\]
by \eqref{eq:q}. This proves the remaining sufficiency in Theorem~\ref{th:weighted}. The reverse implication follows from the one for $L^1$.

For Theorem~\ref{th:main}, assume (i). The preceding bounds give convergence to the exact mean in $L^p$ at each fixed radius. The statistic is nondecreasing in $s$, and the mean has slope at most two. If $0=s_0'<s_1'<\dots<s_k'=S$ is a mesh of width at most $\delta$, then
\[
 \sup_{0\le s\le S}|R_X(s,\alpha)-\E R_X(s,\cdot)|
 \le 2\delta+\max_{0\le i\le k}
              |R_X(s_i',\alpha)-\E R_X(s_i',\cdot)|.
\]
First take $N\to\infty$ at fixed mesh and then $\delta\to0$. For $|X|=N$ the mean differs from $2s$ by at most $2S/N$. This gives (iii), which implies (ii). The converse was proved in Section~\ref{sec:necessity}.
\end{proof}

\newpage
\begin{proposition}\label{prop:variance}
For $|X|\le N$ and $N>2s>0$,
\[
                 \Var R_X(s,\cdot)\ll s\log(2N).
\]
For any nondecreasing $f:\N\to[1,\infty)$ tending to infinity there is an infinite set $A\subset\N$ with $E(A_N)=o(N^3)$ and, for every fixed $s>0$,
\[
                \Var R_{A_N}(s,\cdot)\gg_s \frac{\log N}{f(N)}
\]
for all sufficiently large $N$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:off} the variance is at most $8sN^{-3}\sum_{e,f}1/h(e,f)$. Use \eqref{eq:kernel} up to height $N$, then bound the remaining at most $N^4$ terms by $1/N$ each.

For the construction, take consecutive disjoint intervals of positive integers of lengths
$n_j=\lceil 2^j f(2^{j-1})\rceil$, $j\ge1$. In the $j$th interval select a set $B_j$ of $b_j=2^j$ integers with
\[
               E(B_j)\ll b_j^2+b_j^4/n_j=o(b_j^3).
\]
Such a choice exists by averaging over uniform samples without replacement. There are $O(n_j^3)$ additive quadruples with four distinct entries and $O(n_j^2)$ with three. A specified quadruple with $k$ distinct entries survives with probability at most $(b_j/n_j)^k$. Quadruples with at most two distinct entries contribute $O(b_j^2)$ in every sample.

Let $A=\bigcup_j B_j$. If the prefix ends in block $j$, then $N\asymp 2^j$, $N\ge2^{j-1}$, and its diameter $L$ is $O(N f(N))$. For each finite $Y\subset\Z$, the fourth root of its additive energy is the $L^4$ norm of $\sum_{y\in Y}\exp(2\pi i y\alpha)$. By monotonicity of energy and the triangle inequality,
\[
                E(A_N)^{1/4}\le \sum_{i\le j}E(B_i)^{1/4}=o(N^{3/4}).
\]
For the last step bound all but a fixed initial segment by an arbitrarily small multiple of the corresponding geometric sum.

Put $c_s=1/(8(1+s))$. The arcs of radius $s/(2NL)$ at the reduced fractions of denominator $q\le c_sN$ are disjoint for large $N$, since the centres are separated by at least $(c_s N)^{-2}$ and $L\ge N-1$. On such an arc every pair congruent modulo $q$ contributes. Cauchy--Schwarz on the residue class sizes gives $R_{A_N}\ge N/q-1$, so $R_{A_N}-\E R_{A_N}\ge N/(2q)$. With $\varphi$ denoting Euler's totient we obtain
\[
   \Var R_{A_N}(s,\cdot)\gg_s\frac NL
        \sum_{q\le c_sN}\frac{\varphi(q)}{q^2}\gg_s\frac NL\log N .
\]
The last inequality follows from
$\sum_{n\le x}1/n=\sum_{q\le x}\varphi(q)q^{-2}\sum_{k\le x/q}k^{-2}$.
The same set works for all fixed $s>0$.
\end{proof}

For example, $f(N)=\max\{1,\log\log(3N)\}$ gives divergence of the variance at every fixed positive radius, despite the convergence in Theorem~\ref{th:main}(iii). The lower bound comes from small neighbourhoods of reduced fractions, where many pairs contribute at once.

\section{Two extensions}\label{sec:extensions}

\subsection{Weights on the integers}
A restriction on the support size in Theorem~\ref{th:main} can be replaced by a restriction on the total mass if vertices are counted with weights.

\newpage
\begin{corollary}\label{cor:vertices}
For each $N$ let $(u_x)_{x\in\Z}$ be finitely supported, with $0\le u_x\le1$ and $\sum_xu_x\le N$. Put
\[
 E_u=\sum_d\Big(\sum_x u_xu_{x-d}\Big)^2,\qquad
 R_u(s,\alpha)=\frac1N\sum_{x\ne y}u_xu_y\ind_{\{\|(x-y)\alpha\|<s/N\}}.
\]
Then $E_u=o(N^3)$ is equivalent to convergence of $R_u-\E R_u$ to zero in probability at any one fixed $s>0$. It is also equivalent to convergence in $L^p$ locally uniformly in $s$, as in Theorem~\ref{th:main}(iii), for all $1\le p<2$.
\end{corollary}

\begin{proof}
Suppose $E_u\ge\eps N^3$ along a subsequence and let $\delta=\eps/8$. The contribution from quadruples having a weight below $\delta$ is at most $4\delta N^3$, since three coordinates determine the fourth. Thus $X=\{x:u_x\ge\delta\}$ has $|X|\le N/\delta$ and $E(X)\ge\eps N^3/2$. Apply Lemma~\ref{lem:steps} to $X$ with $K=2s/\delta^2$. The function $\delta^2 G$ from the proof of necessity is dominated by $R_u$, has integral bounded away from zero and vanishes unless $R_u\ge4s$. The argument of \eqref{eq:negative} applies because $\E R_u\le 2s$.

Conversely, include the integers independently in a random set $Y$ with probabilities $u_x$, independently of $\alpha$. The expectation over $Y$ of the ordered statistic at scale $N$ equals $R_u$. Moreover
\[
                    \E_Y E(Y)\le E_u+6(N^2+N).
\]
The terms with distinct coordinates have the desired expectation. For each of the six possible coordinate equalities, either two terms cancel from the additive equation or it reduces to $2x=y+z$. In each case two distinct free values contribute at most the product of their probabilities, and the all-equal case costs at most $N$.

Write $Z=|Y|$. Since $\E_Y e^{tZ}\le\exp(N(e^t-1))$ for $t>0$, we have $\Pr_Y(Z>2N)\le(\mathrm e/4)^N$. Also $\E_Y Z^4\ll N^4$ by expanding in falling factorials. The contribution of this exceptional event to the sampling expectation of the supremum of the absolute centred count is at most $\E_Y[\ind_{\{Z>2N\}}\,2Z^2/N]=o(1)$ by Cauchy--Schwarz.

On $Z\le2N$, use twice the statistic at scale $2N$ and radius $2s$. The quantity $E(Y)/(2N)^3$ tends to zero in probability under the sampling law. The uniform estimates \eqref{eq:l1} and \eqref{eq:q}, by interpolation, therefore give convergence to zero of the sampling average of the $L^p$ norms of the centred counts at each fixed radius. Indeed the norms are bounded there and tend to zero in probability. Minkowski's inequality transfers this to $R_u$. Finally the exact mean
$2s((\sum_x u_x)^2-\sum_xu_x^2)/N^2$ has slope at most two, so the mesh argument applies.
\end{proof}

\subsection{Overlaps of periodic sets in two frequency bands}
The freedom to select edges in Theorem~\ref{th:weighted} gives a local test for excess or deficient overlap. This was the motivation for considering the selected statistic. For an integer $v>0$ define
\[
                        I_v(t)=\ind_{\{\|vt\|<1/N\}}.
\]
Consider a collection of at most $N$ distinct positive integers partitioned into a low-frequency set $L$ and two bands of the form $dW+a$ and $d'W+a'$, where $d,d'$ are fixed positive integers, $W$ is a positive integer and $|a|,|a'|\le R$. When $d=d'$ use one band. Take $R\ge1$ and assume, with $\max\varnothing=0$,
\begin{equation}\label{eq:sep}
              \xi=N\max(R,\max L)/W\longrightarrow0 .
\end{equation}
Let $f$ be any probability average of translates of $\prod_{v\in L}(1-I_v)$ and $z=\int_\T f$. Let $\calP$ be any family of distinct unordered pairs, with one member $u$ from the first band and one member $v$ from the second. For each pair require $h=|d'u-dv|>0$, and write $n(h)$ for the number of pairs with this value.

\newpage
\begin{corollary}\label{cor:bands}
Under \eqref{eq:sep}, uniformly in the choice of the probability average,
\[
 \sum_h n(h)^2=o(N^3)
 \quad\Longrightarrow\quad
 \sum_{\{u,v\}\in\calP}\left|\int_\T f I_u I_v-\frac{4z}{N^2}\right|=o(1).
\]
In particular, if the sum of the signed deficits $4z/N^2-\int_\T fI_uI_v$ is at least $\eta>0$ for all large $N$, then some $\lambda>0$ exists such that the pairs with $n(h)>\lambda N$ account for a signed deficit of at least $\eta/2$ for all large $N$.
\end{corollary}

\begin{proof}
We first estimate a signed sum over an arbitrary subfamily and take $f$ to be a single translate. The estimates will be uniform, so we can average over translates and then separate the positive and negative deficits.

Put $g=\gcd(d,d')$ and $\ell=dd'/g$. For $u=dW+a$ and $v=d'W+a'$ use the integer bases $x=d'a/g$, $y=da'/g$. Then $|x-y|=h/g$. There are at most $N$ distinct bases, and a given unordered base pair occurs at most twice, by injectivity within each band. Split into at most two simple edge families. Each has difference energy at most $\sum_h n(h)^2$.

By translation invariance replace $t$ in the integral by $t+b$, and average over uniform $b\in[0,1/W]$. Keeping $\theta=W(t+b)\bmod1$ unchanged, replace $a(t+b),a'(t+b)$ and the low-frequency phases by their values at $t$, retaining any fixed translation in $f$. Every phase error is at most $\xi/N$. We thus obtain upper and lower bounds by using thresholds $(1\pm\xi)/N$ for the two band events and $(1\mp\xi)/N$ for the events excluded in the low-frequency factor. The resulting two low-frequency indicators depend only on $t$ and have integrals $z+O(\xi)$, by a union bound over $L$.

For either sign put $r=(1\pm\xi)/d$, $r'=(1\pm\xi)/d'$. At fixed $t$, $\theta$ runs once around $\T$. The band conditions are arcs of radii $r/N,r'/N$ around the subgroups of orders $d,d'$ shifted by $-at/d,-a't/d'$ respectively. Their integrated product is
\begin{equation}\label{eq:trapezoid}
 \frac{g}{N}\int_0^{2\min(r,r')}
           \ind_{\{\|(x-y)t\|<\ell(r+r'-v')/N\}}\dif v'.
\end{equation}
Indeed, the unshifted centre differences form the subgroup of order $\ell$ with multiplicity $g$. For large $N$ only the nearest such difference contributes. The overlap length for that difference is the smaller of $2\min(r,r')/N$ and
$\big((r+r')/N-\|(x-y)t\|/\ell\big)_+$, which gives \eqref{eq:trapezoid}.

The mean of \eqref{eq:trapezoid} is $4dd'rr'/N^2$. Apply \eqref{eq:graph} under the integral to each simple family. The radii are bounded, so the summed error is $o(1)$ in $L^1(\T)$, also after multiplication by either low-frequency indicator. Both bounds for any subfamily $\calP'$ give $4z|\calP'|/N^2+O(\xi)+o(1)$. This proves the first assertion.

For any $\lambda_N\to0$ with $\lambda_N>0$, pairs with $n(h)\le\lambda_N N$ have difference energy at most $\lambda_N N|\calP|=o(N^3)$. Their total absolute deficit tends to zero. If the second assertion failed, one could take successive thresholds $1/j$ and increasing exceptional indices to contradict this fact.
\end{proof}

Since each signed deficit is at most $4/N^2$, at least $\eta N^2/8$ pairs are needed in the last assertion. For fixed $h$ there are at most $2N$ pairs, so at least $\eta N/16$ distinct values must have multiplicity greater than $\lambda N$. This conclusion concerns fixed band labels and excludes coincident bases. The argument gives no uniform estimate as the labels grow.

\end{document}